\documentclass[10pt]{article}
\usepackage[letterpaper,margin=0.94in]{geometry}
\usepackage[T1]{fontenc}
\usepackage{lmodern,microtype,amsmath,amssymb,amsthm}
\usepackage[colorlinks=true,linkcolor=blue,citecolor=blue,urlcolor=blue]{hyperref}
\hypersetup{pdfauthor={Peter Graham},pdftitle={Floating-probe engines never beat elastic thermoelectric engines at fixed power, answering a question of Whitney}}
\newtheorem{theorem}{Theorem}
\title{Floating-probe engines never beat elastic thermoelectric engines at fixed power, answering a question of Whitney}
\author{Peter Graham\\ \small\url{https://orcid.org/0009-0007-8493-1505}}
\date{December 26, 2026}
\begin{document}
\maketitle
\begin{abstract}
We study thermoelectric generators with reciprocal Landauer--B\"uttiker scattering of noninteracting electrons and one floating probe that brings electrons to thermal equilibrium.
All heat leaks are passive, including the direct hot--cold leak. The probe draws zero net charge and zero total heat, counting the leaks.
With the larger external channel count available at each end, an elastic filter can match any attainable positive output power at the original bias using no more heat from the hot bath.
We use both balances to fit the current into the channels left by direct transmission.
Lean checks the theorem from the definitions.

This work has not yet been reviewed by experts.
The proof, Lean formalization, checks and text were produced by AI models from OpenAI, Anthropic and Google, working under the author's direction.
\end{abstract}
\medskip

\section{Introduction}
Can relaxation help a thermoelectric engine deliver a prescribed power more efficiently?
Whitney~\cite{W} showed that an energy window optimizes elastic efficiency at fixed power. Section~XV of that paper asks whether relaxation in a floating reservoir can do better.
Whitney's low-power and maximum-power bounds leave the intervening loads open.
Mishra and Benjamin~\cite{MB} studied efficiency at maximum power in edge channels with a voltage and temperature probe.
We use reciprocal Landauer--B\"uttiker scattering of noninteracting electrons. One floating probe thermalizes them and draws zero net charge and zero total heat, leaks included. All leaks are passive, even a direct hot--cold leak.
For each operating point with positive output power we construct an elastic filter that matches both power and bias without drawing more heat from the hot bath. If $n_L,n_R$ count hot and cold channels, the filter has $\max(n_L,n_R)$ channels at each end.

In units $h=k_{\rm B}=1$ write $f_{\beta,\mu}=(1+\exp(\beta(E-\mu)))^{-1}$.
The hot and cold occupations are $x=f_{L,0}$ and $z=f_{R,V}$ for inverse temperatures $0<L<R$ and real bias $V$ (cold chemical potential).
Let $B$ and $y$ denote probe potential and occupation, and $M$ the inverse probe temperature when finite.
For the hot--cold, hot--probe and probe--cold pairs, respectively, let $D,U,W$ be reciprocal transmissions and $F,K,H$ neutral heat currents in the indicated directions.
Write $m(g)=\int_{\mathbb R}g(E)\,dE$ and $q(g)=\int_{\mathbb R}E g(E)\,dE$.
The particle current densities are $d=D(x-z)$, $u=U(x-y)$ and $v=W(y-z)$.
\begin{theorem}\label{thm:main}
Let $0<L<R$ and let $D,U,W$ be measurable and nonnegative with $D+U\le n_L$, $D+W\le n_R$ and $U+W\le n_M$ pointwise for nonnegative integer channel counts. Assume $F\ge0$ and either
$y=f_{M,B}$ with $M>0$, $(M-L)K\ge0$, $(R-M)H\ge0$, or a downward unit step at $B$ (zero temperature) with $K\ge0$, $H\le0$ and any value in $[0,1]$ at the jump.
Suppose
\[
 m(u)=m(v),\qquad q(u)-Bm(u)+K=q(v)-Bm(v)+H .
\]
Put $i=m(d)+m(u)$ and $Q=q(d)+q(u)+K+F$.
If $P=Vi>0$, there exists a measurable elastic transmission $0\le T\le N=\max(n_L,n_R)$ whose density $g=T(x-z)$ has finite absolute zeroth and first moments and satisfies
\[
 m(g)=i,\qquad V m(g)=P,\qquad 0<q(g)\le Q,\qquad P/q(g)\ge P/Q .
\]
\end{theorem}

\noindent\textit{Physical interpretation.} At $E=-\epsilon<0$ use the hole transmission~\cite[Fig.~13 and Eqs.~(13)--(16)]{W}. Counting missing electrons gives $1-f_i(-\epsilon)$, reversing each difference and changing particle and heat weights $-1,\epsilon+\mu_i$ to $1,E-\mu_i$. A pair density $\rho$ out of lead $i$ at potential $\mu_i$ gives currents $m(\rho)$ and $q(\rho)-\mu_i m(\rho)$.
\par By unitarity each of the $n_i$ modes incident from lead $i$ has a unit column at every energy~\cite[Eqs.~(11), (15)]{WT}. Summing their squared norms and using reciprocity gives $n_L=D+U+\mathcal R_L$, $n_R=D+W+\mathcal R_R$ and $n_M=U+W+\mathcal R_M$. Omitting the nonnegative reflections $\mathcal R_i$ gives the port bounds.
\par For $N>0$ every measurable $0\le T\le N$ in the elastic class~\cite[Eq.~(18)]{W} has a reciprocal realization. Its scattering matrix has $N$ symmetric blocks $\left(\begin{smallmatrix}-a&b\\ b&a\end{smallmatrix}\right)$, one per pair of modes across the leads, with $a=\sqrt{1-T/N}$ and $b=\sqrt{T/N}$~\cite[Eq.~(1.24)]{B}. The opposite diagonal signs give column inner product $-ab+ba=0$, and $a^2+b^2=1$. The entries depend continuously on $T$. The blocks form a measurable unitary matrix transmitting $Nb^2=T$ each way.
For $N=0$ the port bounds force zero power. The choice $N=\max(n_L,n_R)$~\cite[Eq.~(76)]{W} can enlarge the smaller external port of the comparison device.

\section{Proof}
The two balances give the probe paths a common current $I=m(u)=m(v)$ and a common energy current $J=q(u)+K=q(v)+H$.
For $V<0$ negate $V,B$, reflect $D,U,W$ under $E\mapsto-E$ and complement the reflected occupations. Leave $K,H,F$ unchanged. This reverses particle current and preserves heat and power. Take $V>0$. Exponential tails of occupation differences give absolute convergence throughout.
At positive probe temperature, $u,v$ have the weak signs of $M(E-B)-LE$ and $R(E-V)-M(E-B)$, respectively.
For either path of density $\rho$ with affine function $aE+b$ and neutral current $k$, passivity gives $aJ+bI=\int (aE+b)\rho\,dE+ak\ge0$.
Adding gives $J\ge sI$ with $s=RV/(R-L)$, and similarly $q(d)\ge s m(d)$.
If $I\le0$, scale $D$ by $i/m(d)\in(0,1]$. The heat change $I q(d)/m(d)\le sI\le J$ fits the budget.

For $I>0$ at least one slope is positive since they sum to $R-L$. For a constant function $b$, the inequality $bI\ge0$ gives $b\ge0$. Among increasing functions choose one with largest root $t$, writing $w$ for its density and $r$ for the other.
Where both functions are nonnegative, $x\ge y\ge z$ and
$0\le w+r\le(N-D)(x-z)$ by the two external channel bounds.
This region is a ray starting at $t$ or, when the other slope is negative, a band $[t,p]$ ending at the other root.
In the latter case $tI<J\le pI$, with strictness since positive current cannot be supported at a point.
The key estimate is
\[
 (p-t)I=(J-tI)+(pI-J)
 \le \int_t^p ((E-t)r+(p-E)w)\,dE
 \le (p-t)\int_t^p(r+w)\,dE .
\]
Indeed, use $r$ in the first difference and $w$ in the second.
The discarded integrands are nonpositive, as is the difference of the corresponding neutral currents.

Restrict $w$ to the region and scale down to mass $I$ if possible, as always on a ray.
Both steps can only reduce the integral of $(E-t)w\ge0$. The scaled moment about $t$ is thus at most $q(w)-tI\le J-tI$ by passivity on the increasing path, so the scaled heat is at most $J$.
If the band leaves a deficit, fill it with a fraction of the restricted $r$. Discarding the tails of $w$ and adding $r$ inside can only decrease the moment about $p$, giving the same bound.
Divide by $x-z$ where positive, extend by zero elsewhere and add the resulting transmission to $D$.
The new density $g$ has $m(g)=i$ and $q(g)\le Q$. As for $d$, we have $q(g)\ge s m(g)=si>0$, yielding the efficiency bound. For a zero-temperature probe the two sides of the heat balance have opposite weak signs, forcing both path densities to vanish almost everywhere. Then $T=D$ works.\qed

\section{Formal verification}
Theorem~\ref{thm:main} is the statement of \texttt{Challenge.engine\_ceiling}, proved by \texttt{Probe.engine\_ceiling} in Lean with Mathlib, using \texttt{propext}, \texttt{Classical.choice} and \texttt{Quot.sound}.
The \href{https://github.com/6/clank-lab/tree/floating-probe-engine-v1/results/floating-probe-engine}{accompanying files} give the proof and build instructions.
Outside Lean are the physical interpretation above and the direct inference that the elastic supremum at that power bounds the efficiency.

\end{document}